\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,microtype,mathtools}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage{tikz,enumitem,xurl}
\usetikzlibrary{arrows.meta,positioning}
\definecolor{ink}{HTML}{183549}
\definecolor{teal}{HTML}{006961}
\definecolor{rust}{HTML}{994329}
\usepackage[colorlinks,linkcolor=teal,urlcolor=teal,citecolor=teal,
 pdftitle={Odd-degree SMITH is PPA-complete},pdfauthor={James Aisenberg}]{hyperref}
\newcommand{\sm}{{\upshape\textsc{Smith}}}
\newcommand{\lf}{{\upshape\textsc{Leaf}}}
\newcommand{\old}{\mathrm{old}}
\newcommand{\new}{\mathrm{new}}
\newcommand{\selt}{\mathcal S}
\newcommand{\sg}{\Sigma}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{remark}[theorem]{Remark}
\newtheorem*{openquestion}{Open Question}
\setlist{itemsep=2pt,topsep=4pt,leftmargin=1.7em}
\title{Odd-degree SMITH is PPA-complete}
\author{James Aisenberg}
\date{}
\begin{document}
\maketitle

\begin{abstract}
Given a Hamiltonian cycle in a finite simple undirected graph in which
every vertex has odd degree, the problem of odd-degree \sm{} is to
find a second Hamiltonian cycle. We prove that this problem is
PPA-complete. We formalize the polynomial-time hardness reduction in
Lean~4. In our construction, every vertex has degree three except for
two adjacent vertices whose common odd degree can be arbitrarily large.
Whether cubic \sm{} is PPA-complete remains~open.
\end{abstract}

\section{Introduction}\label{sec:intro}

Given a Hamiltonian cycle, how hard is it to find another? Smith's theorem,
first published by Tutte~\cite{Tutte1946} (see
\cite[p.~2767]{DeligkasEtAl2024} and \cite[p.~18]{Zhong2018} for the attribution),
says that in a cubic
graph every edge lies on an even number of Hamiltonian cycles.
Thomason~\cite[pp.~259--262]{Thomason1978} extended this to graphs in which
every degree is odd. He fixes an ordered edge of the supplied cycle and joins
two spanning paths starting with that edge when they differ by the reversal
of a suffix. A path has odd degree in this graph exactly when it closes to
a Hamiltonian cycle, so the supplied cycle is an odd-degree vertex and a
second one exists. Following Thomason's walk can take exponentially many
steps, even in cubic graphs~\cite{Krawczyk1999,Cameron2001}.

Papadimitriou~\cite[Theorem~9, p.~516]{Papadimitriou1994} placed odd-degree
\sm{} in PPA and asked whether it is PPA-complete
\cite[open problem~(4), p.~530]{Papadimitriou1994}.
Grigni~\cite[Section~5]{Grigni2001} singled it out as a promising candidate.
Every problem in PPA reduces to finding a second odd-degree vertex in a
graph described succinctly by circuits. In \sm{} the input graph is
explicit, and the parity argument runs on an exponentially large graph of
spanning paths. A hardness proof must therefore carry a succinctly given
graph into the Hamiltonian cycles of an explicit one.

An instance of odd-degree \sm{} consists of an explicit finite simple
undirected graph $G$ in which every degree is odd and a Hamiltonian cycle
$Q$ of $G$. A solution is any Hamiltonian cycle $C$ of $G$ with
$E(C)\ne E(Q)$, edges being unordered and the closing edge counted. We call
Hamiltonian cycles \emph{tours}. No particular edge of $Q$ need occur in $C$.

\begin{theorem}\label{thm:main}
There is a uniform polynomial-time search reduction from circuit \lf{} to
odd-degree \sm{} with the following properties. Every output graph has two
adjacent vertices of equal odd degree, and every other vertex has degree
three. The output has $O(p)$ vertices and edges, where $p$ is the length of
the tape of Section~\ref{sec:bits}, and the common degree of the two
exceptional vertices is at least $108p$. Every tour whose undirected edge
set differs from that of the supplied tour decodes in polynomial time to a
solution of the input.
\end{theorem}

\begin{corollary}\label{cor:complete}
Odd-degree \sm{} is PPA-complete. It remains PPA-complete when all vertices
have degree three except two adjacent vertices of equal odd degree, and the
exceptional degree in such hard instances is unbounded.
\end{corollary}

The input need not identify the two exceptional vertices. We prove
membership in PPA for arbitrary odd degrees in Section~\ref{sec:membership}.

\begin{openquestion}
Is cubic \sm{} PPA-complete?
\end{openquestion}

\paragraph{AI disclosure.}
The proof was generated using OpenAI's GPT~6.3 Astra and Anthropic's
Fable~5.2 and Opus~5.5.

\subsection{Outline of the proof}\label{sec:outline}

We describe the argument from the end. Fix a hub $h$ and a neighbor $s$ of
it. Section~\ref{sec:finish} splices two copies of a graph at the edge $hs$
so that tours of the doubled graph correspond to ordered pairs of tours
through $hs$. It therefore suffices to build a graph in which the tours
through $hs$ correspond bijectively to the leaves of the source, including
the known leaf, whose tour we can write down directly.

\paragraph{A tour chooses one exit.}
A tour through $hs$ leaves $h$ along one further hub edge. This selects a
single location, which we call the \emph{hole}, and forces everything else
up to the phases of some even cycles, which we call \emph{rings}
(Section~\ref{sec:hole}). Whether such a choice gives a tour depends only on
whether a certain degree-two multigraph is connected. We lay out the
positions of a path so that its wire ends realize a sequence of perfect
matchings, the \emph{program}, compared against a \emph{data} matching
supplied by the rings. A hole at the site of the $k$-th program command
compares two successive program matchings by the four-end rule, and it
succeeds exactly when the connectivity test changes at that command
(Section~\ref{sec:match}).

\paragraph{A calculation with one public change.}
The program implements a calculation on a tape of bits
(Sections~\ref{sec:bits} and~\ref{sec:calc}). At each moment it tests a
conjunction of blocks. The test is false on every assignment at the
beginning and at the end. One step, the \emph{public center}, deletes a
fictitious option at each leaf of a bipartite graph of darts
(Section~\ref{sec:darts}) and changes the test on exactly one assignment
per leaf. Every other change happens at a \emph{private center}, which has a
target bit read in only one place at that moment, and the change there is
independent of the target. The site of each private center is occupied by a
link to the ring storing its target. The two alternating phases of a ring
supply the two values of its bit, so a successful hole at the free public
site encodes a leaf.

\paragraph{Hiding the private changes.}
The remaining danger is a hole inside a ring. Sections~\ref{sec:open}
to~\ref{sec:storage} show that every such hole disconnects the graph. The
exterior seen by an active ring depends on one argument of the block at its
center. This argument is a constant except at one block $Y$, and for $Y$ the
needed value is borrowed from an idle read in the neighboring block $X$.
A ring of $34$ positions handles the base case, and each further read costs
eight positions.

\paragraph{One block.}
All operations use one block type $\selt(a,t,x,y)$ with four reads, a
fixed program of $26$ contacts and routes of at most fifteen commands
(Section~\ref{sec:block}). The graph has size linear in the tape length.

\subsection{Related work}\label{sec:related}

Poljak~\cite[Section~2]{Poljak1993} asked for a second cycle through a
specified edge of a supplied Hamiltonian cycle in a cubic graph. Our
intermediate problem also prescribes an edge, and our final problem allows
the solver to choose any different tour. The gap between odd and cubic
degrees matters here. In our reduction one vertex in each half is joined to
every potential exit, and replacing that vertex by a cubic network would
require showing that every tour still selects exactly one exit. Deligkas, Mertzios, Spirakis and Zamaraev~\cite{DeligkasEtAl2024}
approximate the length of a second cycle and give a randomized algorithm
for finding a second Hamiltonian cycle under a minimum-degree hypothesis.

A long walk alone gives no lower bound for other algorithms.
Krawczyk~\cite[Theorem~2]{Krawczyk1999} constructed cubic graphs with
exponentially long walks for Thomason's algorithm.
Cameron~\cite[p.~70 and Section~3]{Cameron2001} found a gap in that proof,
proved an exponential lower bound for a planar variant and noted that her
theorem also applies to Krawczyk's family. Bria\'nski and
Szady~\cite{BrianskiSzady2021} obtained exponentially long walks even on
three-connected cubic planar graphs.
In the cubic bipartite case Zhong~\cite[Theorem~1.1]{Zhong2018}
obtained exponential walks with cyclic edge-connectivity at least four.
Mikkelstrup and Thomassen~\cite{MikkelstrupThomassen2027} raised this
to eight with arbitrarily large treewidth. Bj\"orklund, Kaski and
Nederlof~\cite[Theorem~3]{BjorklundKaskiNederlof2024} proved that on an
$n$-vertex cubic bipartite Pfaffian graph the walk takes at most $n$ steps
for every starting cycle and edge.

Earlier PPA-completeness proofs encode parity by local incidences. Examples
include Grigni's Sperner problem on nonorientable
three-manifolds~\cite{Grigni2001}, two-dimensional
Tucker~\cite{AisenbergBonetBuss2020} and the problems PPA-Circuit CNSS and
PPA-Circuit Chevalley of Belovs et al.~\cite[Theorem~1]{BelovsEtAl2017}.
Here the local choices must be realized by a single spanning cycle. As in
two-thief necklace
splitting~\cite[Definition~2 and Theorem~2.2 of the preprint]{FilosGoldberg}, the parity
graph is implicit in an explicit input. There the input lists beads in
order, and here it lists vertices and edges.
Beame et al.~\cite[Theorem~2]{BeameEtAl1998} reduce \lf{} to
\textsc{Lonely} by assigning each vertex two ports and leaving
one port unmatched at each leaf. Lockhart's reduction to
\textsc{Lonely}~\cite{Lockhart} pairs the two darts with a common
tail at each degree-two vertex. In Section~\ref{sec:darts} we give
these darts distinct colors.

We introduce a variable for each gate and impose its defining equation,
following Tseitin's extension method~\cite[pp.~467--468]{Tseitin1968}.
Keeping the input, copying a result and undoing the computation recalls
Bennett's reversible simulation~\cite{Bennett1973}. Our solver sees every
intermediate matching, so preparation and cleanup must preserve
connectivity even on assignments that fail the test. Rubinstein's path
embeddings for equilibrium problems retain one endpoint while updating the
other. One construction updates a vertex name one bit at a
time~\cite[Section~4.1 of the preprint]{Rubinstein2016a}, and another moves
along line segments that change one encoded block at a
time~\cite[proof of Lemma~3.3 in the preprint]{Rubinstein2016b}. In our
calculation each private center has a single target bit.

We read Hajiaghayi's work on quadratic
Chevalley~\cite[Sections~4.1--4.2]{Hajiaghayi2026} while developing this proof.
His construction uses a complete record,
including its gate values, to check the construction of a second record one
coordinate at a time. This is the closest overlap with
Section~\ref{sec:bits}. His proof routes pairs of ports by two involutions.
Here the two records describe incidences between left objects and darts, and
the only unpaired choices, the fictitious options at leaves, are removed by
one public test. His definitions and the statement of his colored-cube
lemma are available in Lean~\cite{ChevalleyLean}.

Our four-end rule for perfect matchings is implicit in Brouwer, Cohen, Hall
and Wilbrink~\cite[proof of Proposition~5.2, p.~355]{BrouwerEtAl1994} and
explicit in Cygan, Kratsch and Nederlof~\cite[proof of Lemma~4.1, case~(i), p.~12:16]{CyganKratschNederlof2012}. Deleting the hub from a tour through $hs$ leaves a spanning path
in the remaining graph from $s$ to another hub neighbor, and we use the correspondence of Cameron
and Edmonds~\cite[Theorems~0 and~$0^\prime$]{CameronEdmonds1999} in reverse.
To remove the prescribed edge we use a degree-preserving construction that
Klocker, Fleischner and Raidl~\cite{KlockerEtAl2020} attribute to
Leder~\cite{Leder2012}.

\subsection{What has been checked by machine}\label{sec:verify}

We have formalized Theorem~\ref{thm:main} and
Corollary~\ref{cor:complete} in Lean~4.37.0-rc2. The proof uses
Schlesinger's completeness theorem for circuit \lf{} in CSLib
Frontier~\cite{Schlesinger2026}. The
\href{https://github.com/jamesaisenberg/Smith_PPA_hard}{GitHub repository}
contains the formalization and the Python implementation. The
\href{https://jamesaisenberg.github.io/Smith_PPA_hard/}{project website}
includes a guide to the Lean statements, two films and an interactive
version of the example in Section~\ref{sec:example}.
\begin{itemize}
\item \texttt{Routes.lean} and \texttt{Products.lean} prove the properties
of the $26$-contact block of Section~\ref{sec:block}, the two product gates
and every prefix obligation.
\item \texttt{Share.lean} checks the two wire splits of
Section~\ref{sec:shared}, the suppression for constants and the signal
exposed by the idle read. The $32$ labels of \texttt{Outside.lean} describe
an extended window with six external labels, of which only $26$ belong to
the block. \texttt{Compact.lean} and \texttt{CompactChain.lean} check the
passive phases, the active cuts and all additional read counts of
Section~\ref{sec:storage} for that window.
\item \texttt{SharedLayout.lean} works with the unmodified schedule of
visits, the placement $Y,X$ and the four-argument input list. It proves the
addresses, that $Y$ is the unique block whose first argument may be
nonconstant, the source of the shared signal and the state immediately
before the center of $Y$.
\item \texttt{PathMain.lean} proves that, with passive data supplied,
successful free holes of the root path correspond to leaf tapes at position
$124$, and that finding a second such tape is PPA-hard.
\item \texttt{FullPassive.lean} and \texttt{Openings.lean} verify the
connections in the assembled graph. The marked tours correspond to the
leaves by \texttt{ShortComplete.lean}, and the tours after the splice
correspond to ordered pairs of leaves by \texttt{PairedTours.lean}.
\item \texttt{MainTheorem.lean} proves the reduction with at most $1040p$
vertices and $1820p$ edges, the stated degree bound and unboundedness of
the common degree. The same polynomial-time decoder works for every
alternative tour.
\item \texttt{Membership.lean} proves the reverse reduction for all
promised instances. The theorem \texttt{SmithOdd.list\_corollary}
in \texttt{Completeness.lean} gives PPA-completeness with vertex-list
answers, both in general and with exactly two adjacent vertices of equal
degree greater than three and every other vertex cubic.
\end{itemize}

An independent Python implementation of the compiler was tested on $378$
proposal instances, $3{,}008$ incidences in both directions, $14{,}184$
open-center tests, and round trips of eight marked and $24$ doubled tours on
three instances. It also traces every permitted hole in the assembled ring
for $y$ in the one-edge graph of Section~\ref{sec:example}, for the six
valid choices of left record and $x$ with all forward targets zero. These
$348$ checks work directly on the final wire endpoints. They do not
enumerate all tours. A comparison script evaluates both routes, the port
order, both controls, the eight local and extended exteriors, all sixteen
data matchings and the ring tables at six sizes in both Lean and Python. It
establishes agreement for these finite tests and makes no claim about
equivalence of the full compilers.

\subsection{Conventions}\label{sec:conventions}

A uniform search reduction consists of two algorithms running in polynomial
time in the lengths of their arguments. The first maps instances to
instances. The second takes the original input and \emph{any} solution of
its image and returns a solution of the original input.
Papadimitriou~\cite[Section~2]{Papadimitriou1994} defines PPA using
uniformly computed neighbors in graphs of maximum degree two.
Beame et al.~\cite[Section~2.2]{BeameEtAl1998} formulate the canonical
search problem \lf{}, allowing zero as a solution when it is not a leaf.
Schlesinger~\cite{Schlesinger2026} proved in Lean that
circuit \lf{} is complete for the definition of PPA by uniform neighbor
functions in CSLib Frontier. A polynomially balanced, polynomial-time
verifiable relation therefore belongs to PPA exactly when it reduces to
circuit \lf.

Write $\bar b=1-b$, juxtapose bits for AND and use $\oplus$ for exclusive
OR. Brackets denote truth indicators. A tour lists each vertex once in
cyclic order and has length at least three. We take the domain of
\sm{} to consist of the promised inputs. Checking the graph and the
supplied tour takes polynomial time.

\section{Two descriptions of an incidence}\label{sec:darts}

\paragraph{The source.}
We use CSLib Frontier's circuit version of \lf{}~\cite{Schlesinger2026}.
An instance consists of a width $n$ in unary and two Boolean circuits, each proposing an
$n$-bit name on input an $n$-bit name. Two distinct names are joined if each
proposes the other. Duplicate proposals count once, so every degree is at
most two. A self-proposal can stand for a missing neighbor.
Circuits read missing or out-of-range arguments as false, and
outputs are truncated or padded to width $n$. A solution is a nonzero
vertex of degree one, or the zero name if zero has even degree. Testing
zero takes a bounded number of circuit evaluations. If its degree is even,
we use the fixed instance with one edge between the two one-bit names and
decode every answer to the original zero. This also covers $n=0$.
Henceforth zero is a leaf, and by the handshake lemma another leaf exists.

\paragraph{Darts.}
For each edge $u<v$ introduce its two orientations, or \emph{darts}. Put
nonisolated vertices and unordered edges on the left and darts on the
right. A dart is incident to its tail and to its edge. Thus one edge yields
four incidences.
\begin{center}
\begin{tikzpicture}[x=1.44cm,y=1cm,thick,ink,
  obj/.style={draw=ink,fill=ink!5,minimum width=1.2cm,minimum height=.62cm,rounded corners=3pt},
  dart/.style={draw=teal,fill=teal!6,minimum width=1.2cm,minimum height=.62cm,rounded corners=10pt}]
\node[obj](u) at (0,0) {$u$};
\node[dart](a) at (1.65,0) {$(u,v)$};
\node[obj](e) at (3.3,0) {$\{u,v\}$};
\node[dart](b) at (4.95,0) {$(v,u)$};
\node[obj](v) at (6.6,0) {$v$};
\draw (u)--(a)--(e)--(b)--(v);
\foreach \x/\t in {u/0,e/1,v/0} \node[below=1pt of \x,font=\scriptsize\sffamily] {left \t};
\foreach \x in {a,b} \node[below=1pt of \x,font=\scriptsize\sffamily,teal] {right};
\end{tikzpicture}
\end{center}
Replacing each edge by its two incidences gives the bipartite graph
in Hollender's proof of $\mathrm{PPA}\text{-}2=\mathrm{PPA}$
\cite[proof of Proposition~1, p.~6 of the preprint]{Hollender2019}.
See also the hypergraph version in
\cite[proof of Theorem~9, part~(2a)]{GoosEtAl2020}.
We subdivide each incidence once more, with a dart as its new vertex.

Give vertices color $0$ and edges color $1$. Each dart sees one left object
of each color. To distinguish the darts meeting a left object, first color
$(u,v)$ by $2[u>v]+\operatorname{rank}_u(v)$, where the confirmed neighbors
of $u$ are numbered from zero in proposal order. Then simultaneously
recolor each dart of color $3$ with the first of $1,0,2$ absent among the
darts sharing a left object with it.

\begin{lemma}\label{lem:darts}
After recoloring, the darts at each left object have distinct colors in
$\{0,1,2\}$, and the color of a dart is computed with a bounded number of
circuit evaluations. Give each leaf a fictitious option of color $1$. Then
every left object has exactly two options, and deleting the fictitious ones
leaves precisely the incidences. Each incidence can be specified by a left
object and a dart color, or by a dart and a left color.
\end{lemma}

\begin{proof}
Before recoloring, the high bit distinguishes the two darts at an edge and
the low bit distinguishes the darts with a common tail. Color $3$ needs
both bits, so no left object meets two darts of color $3$. A dart of color
$3$ therefore conflicts with at most two other darts, the other dart at its
tail and the other dart at its edge, and neither of these is recolored. One
of the three candidates is absent among their colors, and the recolorings
do not interact. A leaf has one dart. Its rank is zero, so it has color $0$
or $2$ and keeps it. The fictitious color $1$ is therefore new at the leaf.
A vertex of degree two and an edge each meet two darts of distinct colors.
The last assertion holds because each dart sees one left object of each
left color.
\end{proof}

\paragraph{Why the colors matter.}
We will start with two choices at each left object and remove the
fictitious choices in one step. The surviving choices can then be grouped
in pairs in a different way, one pair per dart, and the left color
distinguishes the two members of each new pair. Sections~\ref{sec:bits}
and~\ref{sec:calc} turn this regrouping into a sequence of changes, one per
tape bit, together with the public deletion.

\section{A single Boolean operation}\label{sec:bits}

A block $\selt(a,t,x,y)$ has three states. In the idle state it accepts
every assignment. The other two states have values
\[
 \old=a\bar y,\qquad \new=(a\bar y)\oplus(t\bar x).
\]
Moving between these two states, in either direction, is called a
\emph{center}. Each private center has a target bit, always the fourth
argument, read once and positively. The one public center has no target.
The change at a center is $\old\oplus\new=t\bar x$, which does not read the
fourth argument.

\paragraph{Encoding the options.}
Encode the colors $0,1,2$ by $xy=00,10,01$ respectively. Let $A,T$ indicate
that colors $1$ and $2$ are offered at a left object, and let $D$ indicate a
leaf.

\begin{lemma}\label{lem:offered}
The new state of $\selt(A,T,x,y)$ accepts exactly the codes of the two
options of a left object. The further test $\overline{Dx}$ discards exactly
the fictitious option.
\end{lemma}

\begin{proof}
On $xy=00,10,01,11$ the new state takes the values $A\oplus T,A,T,0$. The
offered sets $\{0,1\},\{0,2\},\{1,2\}$ give $(A,T)=(1,0),(0,1),(1,1)$, and
in each case the accepted codes are the offered ones. Only the fictitious
option has $D=x=1$.
\end{proof}

\paragraph{Two records.}
Use names of length $d=2n$. A vertex $u$ is named $uu$, an edge $uv$ with
$u<v$, and a dart $uv$ with its tail first. Prefix the names with their
colors and keep a separate field for each possible color, setting unused
fields to zero. The two raw records, with names $\ell$ and $r$, are
\[
  (c,\bar c\ell,c\ell), \qquad (x,y,z,zr,xr,yr),\qquad z=\bar x\bar y .
\]
Here $c$ is the left color and products with words are bitwise masks.
The bit $z$ has its own tape position. Its displayed equation is required
for a valid record. Each
side has a lookup circuit. It tests the entire raw record, including zero
padding, validity of its object and correctness of its color. Call these
tests $L_V,R_V$. The left lookup also returns $A,T,D$ and one possible dart
name for each color. The right lookup returns the names of the tail and the
edge of its dart. Unused names may be arbitrary. All computations use only
the local information of Section~\ref{sec:darts}.

Keep both records and the value of every lookup gate on a tape of $p$ bits.
Use only equations $w=ab$ on signed literals or constants. Negation
reverses a sign and OR follows by De Morgan's law. In particular a NOR write
is $w=\bar a\bar b$. Include copies of $A,T$ in the left gate list. Gate
equations determine all intermediate values uniquely, as in Tseitin's
method~\cite{Tseitin1968}.

\paragraph{Building either record from the other.}
Write $L_g,R_g$ for the ordered gate lists. Let $F_0$ first compute $z$ and
then write the three masked fields of the right record from the three dart
names returned on the left. Let $G_0$ write both masked fields on the left
from the two names returned on the right. Set $F=F_0R_g$ and $G=G_0L_g$ in
execution order. In either list every destination is fresh and every
operand is already available. The targets of $F$ and $G$ partition the
tape except for $c,x,y$. Denote by $Y$ the color test of
Lemma~\ref{lem:offered} and by $V$ the deletion test $\overline{Dx}$.

\begin{lemma}\label{lem:swap}
Reading each list as the conjunction of its equations,
\begin{equation}\label{eq:swap}
       L_V L_g\,YV\,F_0 R_g\quad=\quad R_V R_g\,G_0 L_g
\end{equation}
on every assignment of the tape.
\end{lemma}

\begin{proof}
Each side says that the tape describes one genuine incidence together with
its unique gate values. On the left, $L_VL_g$ gives a valid left object of
color $c$ with its gates, and $YV$ says that the code $xy$ is a real option
there. By Lemma~\ref{lem:darts} this option is a dart, $F_0$ writes its
record and $R_g$ its gates. Its right lookup accepts, so $R_V$ holds. The
dart's left neighbor of color $c$ is the original object, so $G_0$
reproduces the left fields. Conversely, on the right, $R_VR_g$ gives a valid
dart and $G_0$ writes its left neighbor of color $c$, whose gates $L_g$
make $L_V$ true. Either left neighbor offers the actual color of this dart
as a real option, so $Y$ and $V$ hold. The left lookup returns this dart
for that color, so $F_0$ holds.
\end{proof}

\section{A calculation with one public change}\label{sec:calc}

Take one block for each row below, repeating $W,Z$ for each equation. At
any time we test the conjunction of the blocks. A dash indicates an unused
state.
\begin{center}
\small\renewcommand\arraystretch{1.18}
\begin{tabular}{@{}lllll@{}}
\toprule
Block & Arguments of $\selt$ & Old & New & Target\\
\midrule
Initial choice $X$ & $0,A,y,x$ & $0$ & $A\bar y$ & $x$\\
Color $Y$ & $A,T,x,y$ & $A\bar y$ & $(A\bar y)\oplus(T\bar x)$ & $y$\\
Public test $V$ & $1,D,\bar x,0$ & $1$ & $\overline{Dx}$ & ---\\
Write $W_w$ & $1,a,\bar b,w$ & $\bar w$ & $[w=ab]$ & $w$\\
Final choice $C$ & $0,R_V,0,c$ & $0$ & $R_V$ & $c$\\
Left check & $1,1,0,L_V$ & --- & $L_V$ & ---\\
Zero check $Z_w$ & $1,1,1,w$ & --- & $\bar w$ & ---\\
\bottomrule
\end{tabular}
\end{center}
Besides executing centers, we may \emph{enable} a state from idle or
\emph{disable} it, along a route of commands specified in
Section~\ref{sec:block}. Lemma~\ref{lem:routes} will show that an assignment
accepted at the enabled endpoint is accepted throughout the route.

\begin{lemma}[Exchange rule]\label{lem:exchange}
Suppose $HU=HV$ on every assignment, where $H,U,V$ are conjunctions of
block states. Keep $H,U$ while enabling all factors of $V$, then keep $H,V$
while disabling all factors of $U$. This preserves the conjunction on every
assignment at every intermediate command. Either list may be empty.
\end{lemma}

\begin{proof}
If $HU$ rejects an assignment, a fixed factor rejects it in the first half,
and a fixed factor of $HV$ rejects it in the second half. If $HU$ accepts,
then so does $HV$, every factor being moved accepts at its enabled
endpoint, hence throughout its route, and idle blocks accept everything.
\end{proof}

\paragraph{Schedule.}
Initially $X$ is old. The left check, the $L_g$ writes and the zero checks
for all $F$ targets are new. Everything else is idle.
\begin{enumerate}
\item Center $X$. Exchange its new state for $Y$ old. Both test $A\bar y$.
\item Center $Y$. Enable $V$ old, which is identically true. Center $V$
publicly.
\item In order through $F$, exchange $Z_w$ new for $W_w$ old and center
$W_w$. Keep each completed equation enabled.
\item Keeping both gate lists, exchange the remaining factors
by~\eqref{eq:swap}. Enable $C$ and the $G_0$ writes new, then disable the
$F_0$ writes, $Y,V$ and the left check.
\item In reverse order through $G$, reverse the center of $W_w$ and exchange
its old state for $Z_w$ new. Finally reverse the center of $C$.
\end{enumerate}

\begin{proposition}\label{prop:calc}
The conjunction is false on every assignment at the beginning and at the
end. Outside centers it never changes. At the public center it changes
exactly on one assignment per leaf, namely the one with $c=0$, the leaf's
vertex record and gates on the left, $xy=10$ and all $F$ targets zero.
\end{proposition}

\begin{proof}
The first conjunction contains $X$ old and the last contains $C$ old, both
identically zero. Steps~1 to~5 change states only by centers and by the
exchange rule, which applies in step~1 because both states test $A\bar y$,
in step~3 because both test $\bar w$, in step~4 by
Lemma~\ref{lem:swap}, and in step~5 by the same identities in reverse.
Write $Z_F$ for the conjunction of the zero tests on all targets of $F$.
Before the public center the conjunction is $Y\,L_VL_g\,Z_F$ times $V$ old,
and after it the factor becomes $\overline{Dx}$. It changes exactly when
$L_VL_gZ_F\,Y\,Dx=1$. Then the left object is a leaf, hence a vertex with
$c=0$, its record and gates are correct, the option $xy=10$ is offered, and
every $F$ target is zero. Every bit of the tape is now determined by the
leaf.
\end{proof}
In particular we can compute the changing assignment of the known leaf
directly.

\paragraph{Isolation.}
Each bit is targeted exactly once, $x,y,c$ by $X,Y,C$ and every other bit by
the unique equation writing it. At that center its only read in any
nonidle block is the fourth argument of the block being centered. This
holds at $X$ and $Y$ since the other choice block is idle and $V$ is not yet
enabled. At a forward write all earlier equations use only earlier
destinations or inputs, later destinations have only zero checks, and the
zero check of the current destination is idle. The same argument applies
backwards on $G$. At $C$ all $G$ writes are idle. This counts even reads
masked by a constant. Consequently the set of assignments on which a
private center changes the conjunction is invariant under flipping the
target. Isolation will allow us to rule out every exit through a storage
ring.

\begin{remark}[A limitation of using only writes and free choices]\label{rem:nor}
Consider a schedule with the same public deletion and empty endpoint
tests. Suppose each private target has just one turn. At that turn it is
either chosen freely (switching between no values and both values), or
written (switching between a prescribed value and a function of the other
bits, for example NOR). Allow either direction and require the guards and
inputs to be independent of that target. Assume that other steps preserve
the accepted set. Weight a tape by $(-1)$ raised to the sum of its free-choice
bits. For each fixed assignment of the other bits satisfying the guard, a free
choice adds or removes two tapes of opposite weight. A write exchanges
the old and new target values at equal weight. The total
accepted weight would therefore be unchanged at private steps. It is zero at
both ends. If the free choices are confined to $c,x,y$, every public
deletion has $(c,x,y)=(0,1,0)$ and hence the same weight, and the public
step changes the total weight by the nonzero number of leaves. This
contradiction explains the role of $Y$, which can
either admit both values of $y$ or exchange their roles, depending on
the other inputs.
\end{remark}

\section{A tour chooses one exit}\label{sec:hole}

We now realize the calculation by a graph. A tour through the marked edge
$hs$ chooses a hole and the phases of the remaining rings. This is the path
viewpoint of Cameron and Edmonds~\cite{CameronEdmonds1999}.
Sections~\ref{sec:match} to~\ref{sec:storage} specify the wires and prove
which choices succeed.

\paragraph{The core.}
Take a path $s=0,1,\ldots,R$ with $R=2L+2$, where $L$ is the number of
commands specified in Section~\ref{sec:finish}. For each bit take an even
cycle, called a \emph{ring}, numbered from zero. Join its position $0$ by a
\emph{link} to a distinct even interior position of the path, called its
\emph{marker}. Add one \emph{chord} per ring between nonconsecutive odd
positions.

Leave one wire end at $s$, two at $R$, and one at every other position
apart from markers, ring entries and chord tips. Pair one end at $R$ to $s$
by the \emph{return wire}. The other pairs are specified below. Replace each
wire $ab$ by a path $a,p_a,p_b,b$ with fresh internal vertices.
The subscripts refer to wire ends, so the two ends at $R$ have distinct
internal vertices. Join a hub
$h$ to $s$ and to every wire vertex $p_a$. This gives a simple graph even
for a wire between consecutive positions. Every vertex except $h$ is cubic,
and $\deg h$ is one plus the even number of wire ends.

\begin{center}
\begin{tikzpicture}[ink,thick,font=\small]
\draw[teal,very thick] (-.28,.36)--(.51,.36);
\draw (.51,.36)--(5.73,.36);
\draw[teal,very thick] (3.1,.36)--(3.1,-.17);
\draw (3.1,-.76) circle(.59);
\draw[rust,dashed] (.51,.36) .. controls (1.55,1.58) and (4.65,1.58) .. (5.73,.36);
\node[rust,font=\scriptsize\sffamily] at (3.1,1.5) {return wire};
\foreach \x/\t in {-.28/h,.51/s,3.1/m,5.73/R}
  \fill[ink] (\x,.36) circle(2.1pt) node[above=1pt,fill=white,inner sep=1.3pt] {$\t$};
\fill (3.1,-.17) circle(2.1pt) node[right=3pt] {$0$};
\node at (3.1,-.76) {bit};
\foreach \x in {1.37,2.23,3.97,4.85} \fill (\x,.36) circle(1.45pt);
\draw[ink!30] (6.45,-1)--(6.45,1);
\begin{scope}[xshift=7.3cm]
\draw[ink!40,dashed] (0,-.6)--(1.35,-.6) (1.35,.6)--(2.7,-.6);
\draw[rust,very thick] (0,.6)--(1.35,.6)--(1.35,-.6)--(4.05,-.6);
\foreach \x/\t in {0/s,1.35/h} \fill (\x,.6) circle(2.1pt) node[above=2pt] {$\t$};
\foreach \x/\t in {0/a,1.35/p_a,2.7/p_b,4.05/b}
  \fill (\x,-.6) circle(2.1pt) node[below=2pt] {$\t$};
\draw[rust] (0,-.6) circle(4pt);
\node[above,align=center,font=\scriptsize\sffamily,rust] at (3.38,.01) {wire redirected\\from $a$ to $s$};
\end{scope}
\end{tikzpicture}
\end{center}

\begin{lemma}[Hole rule]\label{lem:hole}
Tours through $hs$ correspond bijectively to the following choices. Choose
one wire end $a$, the \emph{hole}. Omit a set of core edges forming a
matching that covers every core vertex except $a$. Keep all other core
edges and all wires, with the wire end at $a$ redirected to $s$, and
require the resulting degree-two multigraph to be connected.
\end{lemma}

\begin{proof}
A tour using $hs$ uses exactly one other hub edge $hp_a$. Let $b$ be the
other end of that wire. Since $p_b$ cannot use the hub, the tour contains
$s,h,p_a,p_b,b$ and omits $ap_a$. For every other wire neither internal
vertex can use the hub, so the whole wire path is used. Suppressing these
internal vertices redirects the wire at $a$ to $s$. Every core vertex has
degree three, and its edges outside the core are wire edges and, for $s$,
the edge $hs$. The tour uses all of these except $ap_a$. Hence every core
vertex other than $a$ omits exactly one core edge and $a$ omits none.
Conversely these choices give a spanning union of cycles after restoring
the forced paths, and it is one tour exactly when the multigraph is
connected. This includes $a=s$, where the wire stays put, and $b=s$, where
the redirected wire is a loop and the test fails.
\end{proof}

Throughout, parallel edges are counted and closed components are retained
when tracing paths.

\paragraph{Possible omissions.}
A \emph{gap} is a position that needs no omitted edge along its path or
cycle.

\begin{lemma}\label{lem:omit}
A ring loses its link exactly when it contains the hole. The root path has
exactly one gap, at the hole itself or at the marker of the ring containing
the hole. This gap must be even, and the omissions on the path are then
unique. A ring without the hole, called \emph{passive}, keeps its chord and
has two alternating phases $y$, with $y=1$ when edge $01$ is kept. A ring
containing the hole $j$, called \emph{active}, has gaps at $0$ and $j$.
Either the chord stays and $j$ is odd, or both tips are also gaps and $j$ is
even and strictly between them on the arc avoiding $0$. Each allowed choice
forces all other omissions.
\end{lemma}

\begin{proof}
Let $b$ indicate that the link is omitted and let $a$ indicate that the
hole belongs to this ring. The omitted edges internal to the ring, including
the chord if omitted, match exactly $|V(\text{ring})|-a-b$ vertices.
Since the ring is even, $a=b$. Thus the
root path has one gap. The vertices on each side of it must be paired
consecutively, which is possible precisely for an even gap since $R$ is
even, and is then unique. Omitting the chord of a passive ring would create
just two odd gaps with an odd number of vertices between them, so the chord
stays and the omissions alternate. In an active ring consecutive gaps must
have opposite parity, since the arc between them is paired consecutively.
With the chord kept this forces $j$ odd. With the chord omitted the tips
are odd gaps, and $j$ must separate them.
\end{proof}

\section{Programming the path}\label{sec:match}

A diagram with paired terminals represents disjoint paths between paired
ends, with no closed component. A program matching and a data matching on
the same terminals \emph{pass} when their union is one circuit.

\begin{lemma}[Four ends]\label{lem:four}
Fix all connections except the pairing of four ends. Then the three
possible completions have passing bits of even sum.
\end{lemma}

\begin{proof}
A closed component already present makes all three fail. Otherwise the
exterior consists of two paths, and exactly one pairing closes them
separately~\cite{BrouwerEtAl1994,CyganKratschNederlof2012}. The other two
join them into one circuit.
\end{proof}

Use a pivot terminal $P$. A \emph{command} $(a,b)$ applies to a matching in
which $a,b$ are distinct mates other than $P$, and acts as follows.
\[
\underbrace{(P,d)(a,b)}_{\text{before}}\qquad
\underbrace{(P,a)(d,b)}_{\text{after}}\qquad
\underbrace{(P,b)(d,a)}_{\text{third}} .
\]
By Lemma~\ref{lem:four} the third passes precisely when the test changes.
The inverse command is $(d,b)$ and has the same third pairing.

\paragraph{One cut per command.}
Let $W_0,\dots,W_L$ be the successive program matchings. We assume only
that the first and last tests reject on every tape. Use the extra wire end
at $R$ for the external pivot $P$ on the data side. In $W_0$ use path
position $1$ in place of $P$. Command $k=1,\ldots,L$ has \emph{site} $2k$.
Cut the wire at its first label $a$, join the inner end to $2k$ and the
label end to $2k+1$. Make these cuts in chronological order, including
repeated cuts at the same label. Here is the local picture, with the
unchanged parts of the paths suppressed.

\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,thick,ink,font=\small]
\foreach \shift/\title in {0/Before,4.6/After,9.2/Hole}{
\begin{scope}[xshift=\shift cm]
\node[teal,font=\sffamily\small] at (1.2,1.04) {\title};
\foreach \x/\u/\v in {0/2k-1/d,1.2/2k/b,2.4/2k+1/a}{
 \draw (\x,-.48)--(\x,0);
 \fill (\x,0) circle (2pt);
 \node[below] at (\x,-.48) {$\v$};
 \node[font=\scriptsize,above=1pt] at (\x,0) {$\u$};}
\ifdim\shift pt=0pt
  \draw[very thick,teal] (0,0)--(-.64,0) (1.2,0)--(2.4,0);
  \node[left] at (-.64,0) {$P$};
\else\ifdim\shift pt<7pt
  \draw[very thick,teal] (0,0)--(1.2,0) (2.4,0)--(3.04,0);
  \node[right] at (3.04,0) {$P$};
\else
  \draw[very thick,teal] (0,0)--(2.4,0);
  \draw[white,line width=3pt] (1.2,-.07)--(1.2,-.26);
  \draw[very thick,rust] (1.2,-.48)--(1.2,-.26)--(1.69,-.26);
  \node[right,rust,inner sep=1pt] at (1.69,-.26) {$P$};
\fi\fi
\end{scope}}
\end{tikzpicture}
\end{center}

\begin{lemma}\label{lem:path}
Suppose all rings are passive and supply a fixed data matching. A hole at
$s$ or at either end at $R$ fails. A hole at a site $2k$ that is not a
marker succeeds exactly when the test changes at command $k$.
\end{lemma}

\begin{proof}
Just before command $k$, bridge each cut $i\ge k$ by the edge $(2i,2i+1)$
and each earlier cut by $(2i-1,2i)$. We claim that these connections realize
$W_{k-1}$ with pivot $2k-1$. Initially the bridges undo all cuts. Removing
the current bridge exposes paths from $2k-1,2k,2k+1$ to $d,b,a$
respectively. Joining the first two gives $W_k$ with pivot $2k+1$. The
joined paths are distinct by legality, and all future cuts remain bridged.
This proves the claim by induction.

At a gap $2k$ the two kept edges there join $d$ to $a$, and all other
bridges are as above. The lost wire to $b$ is redirected to $s$, which
connects to $P$ via the return wire and $R$. This is precisely the third
pairing, and Lemma~\ref{lem:four} applies.

At the hole $s$ the return wire stays in place. Position $1$ connects
through $s$ and $R$ to $P$, giving $W_0$. At $R$, losing the return wire
creates a loop at $s$. Losing the pivot wire instead brings $P$ through
$s$ and $R$ to the last pivot $2L+1$, giving $W_L$. Both endpoint tests
reject, regardless of the mates of the pivot.
\end{proof}

At a marker we leave $P$ and the end leading to $b$ open for the child, as
described in Section~\ref{sec:open}.

\section{The matching for a block}\label{sec:block}

A bit $b$ is supplied on six contacts, numbered here from $1$, by the
matching
\[
   \sg_0=(1,2)(3,4)(5,6),\qquad
   \sg_1=(1,4)(2,5)(3,6).
\]
Swapping $2,4$ and $3,5$ complements it. Reversing the six labels preserves
each matching. Both permutations preserve the pair set $(2,3)(4,5)$. With
these two pairs, either signal gives a path through all six contacts from
$1$ to $6$. We use this fact when a read is idle.

\paragraph{Local certificate.}
Use contacts $0,\dots,25$ with pivot $0$. The idle program pairs consecutive
contacts starting at $0$. For the data, put the four signals $t,x,a,y$ end to
end on contacts $1,\ldots,24$ and close with $(25,0)$. Constants use the
corresponding fixed signal. For signed reads permute the data contacts.
Repeated literals still occupy separate slots. Every idle block passes.

The routes to old and new start with the same nine commands $B$. Append $I$
for old or $J$ for new. The center from old to new is $(4,5)$.
\[
\begin{aligned}
 B={}&(8,9)(12,13)(14,15)(22,23)(8,13)(20,21)(2,3)(10,11)(9,1),\\
 I={}&(16,17)(3,20),\\
 J={}&(4,5)(16,17)(5,9)(20,3)(9,16)(4,17).
\end{aligned}
\]

\paragraph{Two copies of one gate.}
Put the signals for $u,v$ on $1,\ldots,12$ and add the program pairs
$(1,10)(2,11)(6,7)$. The six free ends, in order $3,4,5,8,9,12$, now carry
$\sg_{u\bar v}$. Indeed for $(u,v)=(1,0)$ the paths pair $(3,8)(4,9)(5,12)$,
and in the other three cases they pair $(3,4)(5,8)(9,12)$. Both patterns
cover all twelve contacts. Apply this gate to $t,x$ and translate it by $12$
for $a,y$. Write $F=t\bar x$ and $G=a\bar y$ for the outputs.

\begin{lemma}\label{lem:gates}
The endpoint programs reached by $BI$ and $BJ$ pass exactly when $G$ and
$G\oplus F$ hold, and the third pairing of the center passes exactly when
$F$ holds.
\end{lemma}

\begin{proof}
In both endpoint programs the two gates are joined by the pairs
$(8,21)(9,17)(12,15)(16,20)$, and the edges $(24,25),(25,0)$ join $24$ to
$0$. The only ends left are $0,3,4,5$. The old, new and third pairings on
them are respectively
\[
   (0,3)(4,5),\qquad (0,4)(3,5),\qquad (0,5)(3,4).
\]
If $F=G=0$ the two paths between $9$ and $12$ form a circuit and all tests
fail. For $(F,G)=(0,1),(1,0),(1,1)$ the joined gates give the third, old and
new pairing, respectively. Each fails precisely when completed by itself.
Hence the old, new and third tests are $G,\ G\oplus F,\ F$.
\end{proof}

\begin{lemma}\label{lem:routes}
All commands of $B,I,J$ and the center are legal, $BI$ followed by $(4,5)$
reaches the same matching as $BJ$, and every assignment accepted at an
endpoint of a route is accepted after every prefix of that route.
\end{lemma}

\begin{proof}
Start with the idle mate array $m$. At each command $(u,v)$ check $m[u]=v$
and update the two pairs as in Section~\ref{sec:match}. This verifies
legality and gives identical arrays for $BI(4,5)$ and $BJ$. To check a
prefix, for each data matching $q$ iterate $i\mapsto q[m[i]]$ from $0$. The
union is one circuit exactly when the first return to $0$ occurs at time
$13$. Set bit $8a+4t+2x+y$ of a sixteen-bit mask for each pass. The idle
matching and all prefixes of $B$ give $\mathtt{FFFF}$. The successive masks
after $B$ are
\[
\begin{array}{ll}
I & \mathtt{FFFF},\ \mathtt{5500}\\
J & \mathtt{FFFF},\ \mathtt{7530},\ \mathtt{7530},\ \mathtt{7530},\ \mathtt{EFFF},\ \mathtt{6530}.
\end{array}
\]
The final masks $\mathtt{5500}$ and $\mathtt{6530}$ are the truth tables of
$a\bar y$ and $(a\bar y)\oplus(t\bar x)$, and every bit in a final mask
occurs in every mask along its route.
\end{proof}

\paragraph{Putting blocks in series.}
For $b$ blocks use global labels $0,\dots,26b+3$ and pivot $P=0$. Block $i$,
starting with $i=0$, translates local labels by $u=2+26i$. Replace its local
data edge $(0,25)$ by a connection from local $25$ to $e=u+26$ in global
coordinates. It now supplies a path from $u$ to $e$ and possibly closed
components, which occur exactly when it fails. Add the program pairs
$(0,1),(26b+2,26b+3)$ and the data pairs $(1,2),(26b+3,0)$. The test is
then the conjunction of all blocks. Place $Y$ first and $X$ second in space,
regardless of the order of visits. The reason appears in
Section~\ref{sec:open}.

\section{What a storage ring must do}\label{sec:open}

\paragraph{Visiting a block.}
Let $b,f$ be the current program mates of $u,e$. To run a local word,
issue
\[
 (e,f),\quad (b,u),\quad \text{local word},\quad(e,u),\quad(1,f).
\]
In the word use $P$ for local $0$ and translate other labels by $u$.

\begin{lemma}\label{lem:visit}
Entry and exit preserve the test on every assignment, and during the word
the test is exactly the conjunction of all blocks including the current
local state.
\end{lemma}

\begin{proof}
The first two commands successively replace
\[
 (P,1)(u,b)(e,f)\ \longrightarrow\
 (P,e)(u,b)(1,f)\ \longrightarrow\ (P,b)(e,u)(1,f).
\]
Cutting the three pairs leaves paths from $1$ to $u$, from $b$ to $e$ and
from $f$ to $P$, and possibly detached circuits. Each displayed matching
joins the three paths in one circuit. During the word the middle path has
the updated mate of $P$ in place of $b$. The last two commands undo the
framing with this updated mate.
\end{proof}

\paragraph{Opening the target.}
Use $a,t,x,y$ for the four arguments of the block being centered.
These are local names. For example, in $X$ the local $x$ and $y$ are
the tape bits $y$ and $x$, respectively.
At a private center put a marker on the root path. Number the child
terminals starting at $0$ on the exterior side of the entry link. Terminal
$1$ takes the wire that would have ended at the marker. Terminals
$2,\ldots,7$ correspond to local contacts $19,22,23,20,21,24$ in that order,
which complements the target signal. In a passive phase $y$ the child must
restore $(0,1)$ and supply $\sg_{1-y}$ in this order, so the block sees
$\sg_y$.

\begin{lemma}\label{lem:opencenter}
Suppose the hole lies in the child of a private center. If $t\bar x=0$ for
the block being centered, the exterior has a closed circuit avoiding every
open end. Otherwise the remaining paths pair terminals $1,\ldots,6$ by
\[
 H_0=(1,5)(2,6)(3,4),\qquad H_1=(1,2)(3,5)(4,6),
\]
where the subscript is the first argument $a$, and terminal $7$ leads into
the return.
\end{lemma}

\begin{proof}
In the passive case terminal $0$ meets ring position $0$ by the link.
With a hole in this child, the link is omitted and the marker joins its
two neighbors on the root path. Now terminal $0$ denotes the redirected
end at $s$, leading to $P$, and is distinct from ring position $0$.
Terminal $1$ still leads to the mate $b$, local contact $5$. Reversing the center gives the same
third pairing, so it suffices to treat the forward center. Delete $(0,5)$
from the third pairing of Lemma~\ref{lem:gates} and omit the target signal.
For $t=0$ the contacts $3,4$ form a circuit. For $t=x=1$ the circuit is on
$\{1,3,4,6,7,10\}$. Both avoid every open end. Otherwise $t\bar x=1$, and
tracing gives $H_a$. For instance the first pair in $H_0$ traces
$5,2,11,12,15,16,20$ in local labels. The paths account for all contacts.
\end{proof}

\paragraph{The return.}
From local $24$ follow $25$ to $e$, then $u$, the earlier blocks backwards
to $1$, the pair $(1,f)$ and the later blocks forwards to $P$. By isolation,
all other reads of the target are in idle blocks. A circuit in another
nonidle block survives and makes every test fail. Otherwise the return is a
path interrupted only by these reads. Each idle block is traversed in
order, even when it contains several reads of the target.

\paragraph{Where the control comes from.}
The two matchings $H_0,H_1$ differ, so the child must know $a$. Only $Y$ has
a variable first argument. Its return goes straight into the idle block
$X$, whose first signal is precisely $A$, and the next signal there reads
$y$. Hence the child of $y$ can use the first signal of $X$ before
encountering any other read of its target. This is why the spatial order
$Y,X$ matters. The left labels of $Y,X$ are $2,28$. At the center of $Y$ its
local $24$ has global label $26$. It reaches the first data contact of $X$
along
\[
 26\longrightarrow27\longrightarrow28\longrightarrow2
 \longrightarrow1\longrightarrow29.
\]
Here $28$ is $e$, $2$ is $u$ and $29$ is $f$. Contacts $29,\ldots,34$ carry
$A$, and the next read of $y$ begins at $35$.

\section{Sharing a read between two blocks}\label{sec:shared}

The same two wires serve different purposes at different times. When $X$
makes its choice it needs the value of $A$. Later, at the center of $Y$,
those wires belong to an idle read.

\paragraph{The two cuts.}
After making all command cuts, split the junction between program and data
at local contacts $2$ and $4$ of $X$. Attach the two sides at $2$ to
terminals $8$ and $9$ of the ring for $y$, data side first. At $4$ use $10$
and $11$ in the same order. These are fixed connections. In the passive
phase the pairs $(8,9),(10,11)$ repair both cuts regardless of the state of
$X$, including during the center of $X$. The argument does not require the
original program edges at $2$ and $4$ to have survived the command cuts.

\begin{center}
\begin{tikzpicture}[x=1.52cm,y=.8cm,thick,ink,font=\small]
\foreach \i in {1,...,6} {
  \node[circle,draw=teal,fill=teal!5,inner sep=3pt] (c\i) at (\i,0) {$\i$};
}
\draw (c1.west)--(.36,0) node[left] {$7$};
\draw (c6.east)--(6.64,0) node[right] {$12$};
\foreach \i/\j/\s/\t in {2/3/8/9,4/5/10/11}{
  \draw (c\i.north)--(\i,1.04) node[above] {$\s$};
  \draw (c\j.north)--(\j,1.04) node[above] {$\t$};
  \draw[rust,very thick] (\i,1.04)--(\j,1.04);
  \fill[rust] (\i,1.04) circle (2pt) (\j,1.04) circle (2pt);
}
\node[teal,font=\sffamily\small] at (3.5,-.8) {Six contacts of the first signal in $X$};
\end{tikzpicture}
\end{center}
\noindent The numbered circles carry $\sg_A$. The upper segments show the
two paths supplied by a passive ring, with the idle program paths to
contacts $3$ and $5$ drawn short. When the ring is active, opening these two
paths exposes $\sg_A$ on terminals $7,\ldots,12$. Label the onward end $13$
and include the straight continuation $(12,13)$ in the ring calculation. It
adds no position. For example, with $A=1$ the three paths are
$(7,10),(8,11),(9,12)$, since the first data contact leads to the fourth,
the second to the fifth and the third to the sixth.

\begin{lemma}[Interface]\label{lem:interface}
At a private center the required passive matching is~\eqref{eq:child}.
If $t\bar x=1$ and all other nonidle blocks pass, the active exterior
is~\eqref{eq:ext}. Explicitly, the two matchings are
\begin{align}
  &(0,1)(8,9)(10,11)(12,13)\ \cup\ \sg_{1-y}\text{ on }2,\ldots,7,
  \label{eq:child}\\
 E_a={}& H_a\ \cup\ \sg_a\text{ on }7,\ldots,12\ \cup\ (13,0),
  \label{eq:ext}
\end{align}
where $(13,0)$ still passes through the remaining reads of the target.
\end{lemma}

\begin{proof}
For $Y$ this is Lemma~\ref{lem:opencenter} together with the cuts above.
For constant $a$ implement $\sg_a$ by fixed wires. Suppressing the straight
continuation, the connections on the ring side are
\[
\begin{array}{c|ccc}
 a=0 &(7,8)&(9,10)&(11,13)\\
 a=1 &(7,10)&(11,8)&(9,13),
\end{array}
\]
where $7$ denotes the end at the ring, and $13$ is attached to local $24$.
The passive pairs give a path from $7$ to $13$ covering all four
intermediate ends in either row. The active calculation is
exactly~\eqref{eq:ext} with $(12,13)$ suppressed.
\end{proof}

\paragraph{Additional reads.}
For each remaining read of the target on the return, number its contacts so
that the path enters at $6$ and leaves at $1$. Keep the usual order in
earlier blocks and reverse it in later ones, then apply the sign
permutation. Both operations preserve $(2,3),(4,5)$. Each such group
requires $\sg_y$ before its sign permutation. In~\eqref{eq:ext} expand the
edge from $13$ to $0$ by these groups in traversal order. Thus each
new group is inserted next to terminal $0$. The order is fixed before
choosing phases, since all these reads occur in idle blocks. The two failure
circuits of Lemma~\ref{lem:opencenter} avoid this expansion.

\section{One storage ring for any number of reads}\label{sec:storage}

\paragraph{The fixed part.}
Number the ring positions $0,\ldots,33$, with entry $0$ and chord $(11,17)$.
Terminals $1,\ldots,11$ go by wires to the following positions in order.
\[
 28,\ 26,\ 22,\ 30,\ 8,\ 21,\ 4,\ 2,\ 14,\ 32,\ 19 .
\]
Pair the remaining positions by the following wires.
\[
 (1,10)(3,15)(5,20)(6,31)(7,12)(9,13)(16,29)(18,25)(23,27)(24,33).
\]

\begin{proposition}[Base ring]\label{prop:base}
In either passive phase, tracing from terminal $0$ along the entry link and
then from each unused terminal gives~\eqref{eq:child} and visits every
position. For every allowed active hole and either value of $a$, adding
$E_a$ and the straight wire $(12,13)$ leaves at least two circuits.
\end{proposition}

\begin{proof}
The passive assertion is checked by tracing. For an active hole, use gaps
$0,j$ for an odd hole and $0,11,j,17$ for an even one, keeping the chord
only in the odd case. From each gap $u$ to the next gap $v$, taking $34$ for
the final one, keep the edges starting at $u,u+2,\ldots,v-1$. Move the wire
end at $j$ to terminal $0$. From each still unmarked vertex mark its circuit
and count one. By Lemma~\ref{lem:omit} the holes are the odd positions other
than $11,17$ and the even positions $12,14,16$. The counts are as follows.
\begin{center}
\small
\begin{tabular}{@{}lcc@{}}\toprule
Hole $j$ & $a=0$ & $a=1$\\\midrule
Odd, other than $11,17$ & 2 & 2\\
$12$ & 3 & 2\\
$14,16$ & 2 & 2\\\bottomrule
\end{tabular}
\end{center}
\end{proof}

\paragraph{One more read.}
Replace the edge from the last position to the entry by a path through
eight new positions $0',\ldots,7'$ in order. Join $0'$ to $7'$ by a wire.
Number the new read contacts $1,\ldots,6$ as in Section~\ref{sec:shared}, and
wire positions $1',\ldots,6'$ respectively to $5,6,3,4,1,2$.
\begin{center}
\begin{tikzpicture}[x=1.12cm,y=.72cm,thick,ink,font=\small]
\draw (-1,0)--(8,0);
\draw[rust] (0,0) .. controls (0,1.4) and (7,1.4) .. (7,0);
\foreach \x in {0,...,7} {\fill (\x,0) circle(2pt) node[above=1pt,fill=white,inner sep=1.6pt] {$\x'$};}
\foreach \x/\t in {1/5,2/6,3/3,4/4,5/1,6/2} {
  \draw[teal] (\x,0)--(\x,-.72);
  \fill[teal] (\x,-.72) circle(1.8pt) node[below=1pt] {$\t$};}
\node[left] at (-1,0) {last}; \node[right] at (8,0) {entry};
\end{tikzpicture}
\end{center}

\begin{lemma}[Extension]\label{lem:extension}
A ring with $34+8k$ positions built from the base by $k$ such insertions
supplies~\eqref{eq:child} and $\sg_y$ on each added group in passive phase
$y$, with no other circuit. Every allowed active hole, with the exterior
$E_a$ expanded by the $k$ groups, leaves more than one circuit.
\end{lemma}

\begin{proof}
We argue by induction on $k$, the base being Proposition~\ref{prop:base}. If
the old edge was kept, the wire $0'7'$ replaces it along a path and the three
intervening kept edges $1'2',3'4',5'6'$ give $\sg_0$. Otherwise the kept
edges $0'1',2'3',4'5',6'7'$ and the wire give $\sg_1$. Phase $0$ keeps the old
edge, since the ring is even and phase $1$ keeps $01$, which proves the
passive assertion. An old hole keeps both edges at the entry, so it sees
the old path and a through read, and the induction hypothesis applies.

For a new hole the following cuts separate terminal $0$ from the entry.
\begin{center}
\small
\begin{tabular}{@{}ccc@{}}\toprule
Hole & Positions with terminal 0 & Contacts with terminal 0\\\midrule
$1'$ & $3',4',5',6'$ & $1,2,3,4,5$\\
$3'$ & $5',6'$ & $1,2,3$\\
$5'$ & none & $1$\\
$7'$ & $0',1',4',5'$ & $1,4,5$\\\bottomrule
\end{tabular}
\end{center}
Indeed the wire at the hole moves to terminal $0$. The entry joins $7'$, the
old return joins contact $6$, and contact $1$ joins terminal $0$. Put all old
vertices except terminal $0$ on the entry side. Keep the edges $i'(i+1)'$
for even $i$ before the hole and for odd $i$ from the hole on. No retained
connection crosses the cut.
\end{proof}

\begin{remark}[Why eight positions]
For an insertion in one edge that preserves all old wires and supplies the
read independently of the old path, eight positions are needed. No two
contacts can be wired together, since $\sg_0$ and $\sg_1$ share no pair,
so each contact needs its own position. In the phase preserving the old
edge, the first and last new positions lie on the through path and cannot
serve any contact.
\end{remark}

\section{Recovering precisely the leaves}\label{sec:finish}

Start the root matching in the initial state of Section~\ref{sec:calc} and
use one visit per route or center, so the pivot has mate $1$ between
visits. The root word thus has $L$ commands, the private centers are the
markers, and the public center is free.

\begin{proposition}[Suppression]\label{prop:suppress}
After setting aside root-path edges, ring edges, links and chords, the
fixed wiring
consists of paths between free ends. Suppressing their internal junctions
commutes with redirection at a hole.
\end{proposition}

\begin{proof}
Set aside the edges just listed. Each wire end has degree one and each
intermediate junction degree two, so every component is a path or a
circuit. Consider the diagram before suppression, with the hole at the
public center and the phases set by the known leaf. Replacing the paths
through each passive ring by their terminal pairs preserves all components,
since the paths cover the ring. Undoing bridged cuts also preserves every
component. The resulting test passes by the calculation above. Any circuit
consisting only of wire junctions would have survived as a separate
component, which is impossible. Suppress each chain,
retaining its two ends, and expand the resulting wires as in
Section~\ref{sec:hole}. Redirection acts on an end of a chain and therefore
commutes with suppression.
\end{proof}

\begin{theorem}[Marked tours]\label{thm:marked}
The tours through $hs$ correspond bijectively to the leaves of the
normalized source.
\end{theorem}

\begin{proof}
By Lemma~\ref{lem:hole} a tour is a hole together with forced choices. A
hole in a child disconnects the proposed tour by Lemma~\ref{lem:opencenter} when
$t\bar x=0$ or another nonidle block has a circuit, and by
Lemmas~\ref{lem:interface} and~\ref{lem:extension} otherwise. A hole at $s$ or
$R$ fails by Lemma~\ref{lem:path}. For a free root hole all children are
passive and supply an assignment, and the hole succeeds exactly when the
test changes at its command. Framing commands preserve the test by
Lemma~\ref{lem:visit}, and enabling and disabling preserve it by
Lemmas~\ref{lem:exchange} and~\ref{lem:routes}. Private centers are
occupied by entry links. Visits cost $15$ commands for an old route, $19$
for a new route and $5$ for a center, so the public center is command
$5+15+19+5+15+3=62$. Hence the only possible hole is at position $124$, and
by Proposition~\ref{prop:calc} it succeeds on exactly one assignment per
leaf. Conversely each such assignment fixes the hole and every alternating
phase, and Lemma~\ref{lem:omit} gives exactly one undirected marked tour.
Read the phases from the edges $01$ in the children and take the first $n$
bits of the first left name field to recover the leaf.
\end{proof}

\paragraph{Removing the mark.}
Use the degree-preserving splice attributed to
Leder~\cite{KlockerEtAl2020,Leder2012}. In two disjoint copies replace
$h_0s_0,h_1s_1$ by $h_0h_1,s_0s_1$. Every degree is preserved, so the hubs
are adjacent of equal odd degree and every other vertex is cubic. A tour
crosses the cut between the copies a positive even number of times, so it
uses both new edges. Cutting them and restoring the marks gives a bijection
with ordered pairs of marked tours. Supply the pair for the zero leaf twice.
Every different tour yields a nonzero leaf in at least one half, with the
initial fallback applied when appropriate. This proves the decoding
assertion of Theorem~\ref{thm:main}.

\paragraph{Size and uniformity.}
There are $p-3$ equations, $2p-1$ blocks and $p$ children. Each block has
bounded length and is visited a bounded number of times. Let $M$ count the
variable reads with multiplicity, $r$ the path and ring positions and $f$
the free ends. Then
\[
 L=39p+95d+47,\quad r=2L+3+34p+8(M-p),\quad f=r+1-4p .
\]
Each equation costs $15+19+5$ for writing or erasing, including its zero
check. The exchange in step~4 moves $5+5d$ states at cost $19$ each, and the
remaining choice and public visits cost $69$. Each child removes its marker,
entry and two chord tips from the free ends, while $R$ contributes one
extra end. The doubled graph has $2(r+f+1)$ vertices and two adjacent hubs
of degree $f+1\ge108p$ since $M\ge p$ and $L\ge39p$. Summing degrees
gives $3r+4f+1$ edges. As $M\le4(2p-1)$, both counts are $O(p)$.

The lookups use comparators, masks and a bounded number of evaluations of
the original circuits. Comparing indices to list lengths requires no
iteration up to their numeric values. Thus $p$ is polynomial in the input
length. Array operations, path tracing, printing binary labels, walking the
known tour and reading a returned tour all take polynomial time.
The decoder is defined on every list. Its correctness is required only on
solutions. This completes the proof of Theorem~\ref{thm:main}.

\paragraph{Encoding a tour.}
The Lean formalization also allows a tour to be given by a string of
$b^2$ bits, where $b$ is the length of the input vertex list $V$.
For each vertex of the tour, let $j$ be the first zero-based index of
its label in $V$. Write $j$ ones followed by $b-j$ zeros. If $V$ repeats
labels, pad the tour to $b$ entries with the label zero before encoding,
taking $j=b$ if zero is absent from $V$. To decode, read one block of
$b$ bits per distinct vertex. Use its Hamming weight as an index into $V$,
returning the label zero for an out-of-range index. Thus decoding recovers
the tour and ignores the padding. Both conversions take polynomial time.

\section{Membership}\label{sec:membership}

Fix the first oriented edge of the supplied tour in any odd-degree instance. We
follow Thomason's rotation argument~\cite[pp.~260--261]{Thomason1978} and
Papadimitriou's local pairing method~\cite[pp.~500, 505 and
516]{Papadimitriou1994}. For a spanning path $(v_1,\ldots,v_m)$ with this
initial edge, reverse the suffix after $v_i$ whenever $v_i$ is adjacent to
$v_m$ and $2\le i\le m-2$. This is an involution for each legal index. The
number of legal indices is
\[
                  \deg(v_m)-1-[v_m\sim v_1],
\]
which is odd exactly for paths closing to tours. Each tour through the edge
gives one such path. Make a vertex for every legal pair of a path and an
index. Join each pair to the pair obtained by rotation at the same
index. Within each path, pair the first legal index with the last, the
second with the penultimate, and so on. An odd list leaves just the middle
index unpaired. Rotation changes the path, so the two kinds of edges are
distinct. The leaves are precisely the closing paths with their middle
indices. Two such paths with the same tour edge set agree throughout,
since their first oriented edge fixes every subsequent step.

For an input vertex list of length $b$, use names of $1+b^2+b$ bits.
Reserve the all-zero name for the supplied tour with its middle index.
Every other valid name begins with a one. Encode the spanning path in
the next $b^2$ bits by the rule for tours in Section~\ref{sec:finish}.
The final $b$ bits give the zero-based pivot index in unary, padded
with zeros. Isolate any record that fails the path or pivot test or
does not reproduce its name upon re-encoding. The two neighbor
functions run in polynomial time. Unrolling
their computations gives uniform polynomial-size circuits on names of
the prescribed width~\cite{Schlesinger2026}. Another leaf gives a different
tour. This proves membership and Corollary~\ref{cor:complete}.

\newpage
\section{An example with one input edge}\label{sec:example}

Let $n=1$ and let the proposals be the constants $1$ and $0$, in that order.
The two darts have colors $0$ and $2$. The table gives the entire incidence
calculation before writing gate values.
\begin{center}
\small\renewcommand\arraystretch{1.18}
\begin{tabular}{@{}lcccccl@{}}\toprule
Object & $c$ & $\ell$ & $AT$ & Offered $xy$ & Deleted & Surviving $xy\mapsto r$\\\midrule
Vertex $0$ &0&00&10&00, 10&10&$00\mapsto01$\\
Edge $\{0,1\}$ &1&01&01&00, 01&---&$00\mapsto01,\ 01\mapsto10$\\
Vertex $1$ &0&11&11&10, 01&10&$01\mapsto10$\\\bottomrule
\end{tabular}
\end{center}
For example the dart $10$ has $xy=01$ and $z=0$, so its right record has
only the last name field active. With $c=0$ it recovers the vertex named
$11$, and with $c=1$ the edge named $01$. The public step selects the two
deleted options, and these give exactly the two marked tours. Splicing
gives four tours, of which three differ from the supplied one and all
three decode to leaf $1$.

The accompanying compiler uses $p=127$, $M=508$, $L=5190$ and $r=17749$. The
doubled graph has $69984$ vertices, $122216$ edges and hub degree $17243$.
These figures depend on the circuit simplifications and on the root layout.
For example, $y$ is bit $68$ and has eleven reads including its own center.
Its ten additional reads give a ring of $34+8\cdot10=114$ positions, linked
to position $84$ of the root path.

To read a concrete answer, take the supplied pair $(0,0)$ and compare it
with $(0,1)$. In the second half the vertex field changes from $00$ to
$11$. Its first bit is tape bit $2$ (the first bit is the color $c$).
Ring $2$ has $34+8\cdot4=66$ positions. Its local edge $\{0,1\}$ is
omitted in the supplied tour and kept in the new one. Thus the changed
field identifies vertex $1$. In both halves the public hole stays at position $124$.


{\small
\begin{thebibliography}{10}

\bibitem{AisenbergBonetBuss2020}
James Aisenberg, Maria~Luisa Bonet, and Sam Buss.
\newblock {2-D Tucker is PPA complete}.
\newblock {\em Journal of Computer and System Sciences}, 108:92--103, 2020.
\newblock
  \href{https://doi.org/10.1016/j.jcss.2019.09.002}{doi:10.1016/j.jcss.2019.09.002}.

\bibitem{BeameEtAl1998}
Paul Beame, Stephen Cook, Jeff Edmonds, Russell Impagliazzo, and Toniann
  Pitassi.
\newblock The relative complexity of {NP} search problems.
\newblock {\em Journal of Computer and System Sciences}, 57(1):3--19, 1998.
\newblock
  \href{https://doi.org/10.1006/jcss.1998.1575}{doi:10.1006/jcss.1998.1575}.
  \href{https://homes.cs.washington.edu/~beame/papers/NPSearchJournal.pdf}{Full
  text}.

\bibitem{BelovsEtAl2017}
Aleksandrs Belovs, Gábor Ivanyos, Youming Qiao, Miklos Santha, and Siyi Yang.
\newblock {On the Polynomial Parity Argument Complexity of the Combinatorial
  Nullstellensatz}.
\newblock In {\em 32nd Computational Complexity Conference ({CCC} 2017)},
  volume~79 of {\em LIPIcs}, pages 30:1--30:24, 2017.
\newblock
  \href{https://doi.org/10.4230/LIPIcs.CCC.2017.30}{doi:10.4230/LIPIcs.CCC.2017.30}.
  \href{https://arxiv.org/abs/1710.08602v2}{arXiv:1710.08602v2}.

\bibitem{Bennett1973}
Charles~H. Bennett.
\newblock {Logical Reversibility of Computation}.
\newblock {\em IBM Journal of Research and Development}, 17(6):525--532, 1973.
\newblock \href{https://doi.org/10.1147/rd.176.0525}{doi:10.1147/rd.176.0525}.
  \href{https://www.cs.princeton.edu/courses/archive/fall04/cos576/papers/bennett73.html}{Transcription}.

\bibitem{BjorklundKaskiNederlof2024}
Andreas Bj{\"o}rklund, Petteri Kaski, and Jesper Nederlof.
\newblock Another {Hamiltonian} cycle in bipartite {Pfaffian} graphs.
\newblock In {\em 51st International Colloquium on Automata, Languages, and
  Programming ({ICALP} 2024)}, volume 297 of {\em LIPIcs}, pages 26:1--26:20,
  2024.
\newblock
  \href{https://doi.org/10.4230/LIPIcs.ICALP.2024.26}{doi:10.4230/LIPIcs.ICALP.2024.26}.

\bibitem{BrianskiSzady2021}
Marcin Bria{\'n}ski and Adam Szady.
\newblock A short note on graphs with long {Thomason} chains.
\newblock {\em Discrete Mathematics}, 345(1):112624, 2022.
\newblock
  \href{https://doi.org/10.1016/j.disc.2021.112624}{doi:10.1016/j.disc.2021.112624}.
  \href{https://arxiv.org/abs/1903.02515v2}{arXiv:1903.02515v2}.

\bibitem{BrouwerEtAl1994}
A.~E. Brouwer, A.~M. Cohen, J.~I. Hall, and H.~A. Wilbrink.
\newblock Near polygons and {Fischer} spaces.
\newblock {\em Geometriae Dedicata}, 49(3):349--368, 1994.
\newblock \href{https://doi.org/10.1007/BF01264034}{doi:10.1007/BF01264034}.

\bibitem{Cameron2001}
Kathie Cameron.
\newblock {Thomason}'s algorithm for finding a second {Hamiltonian} circuit
  through a given edge in a cubic graph is exponential on {Krawczyk}'s graphs.
\newblock {\em Discrete Mathematics}, 235(1--3):69--77, 2001.
\newblock
  \href{https://doi.org/10.1016/S0012-365X(00)00260-0}{doi:10.1016/S0012-365X(00)00260-0}.

\bibitem{CameronEdmonds1999}
Kathie Cameron and Jack Edmonds.
\newblock Some graphic uses of an even number of odd nodes.
\newblock {\em Annales de l'Institut Fourier}, 49(3):815--827, 1999.
\newblock \href{https://doi.org/10.5802/aif.1694}{doi:10.5802/aif.1694}.

\bibitem{CyganKratschNederlof2012}
Marek Cygan, Stefan Kratsch, and Jesper Nederlof.
\newblock {Fast Hamiltonicity checking via bases of perfect matchings}.
\newblock {\em Journal of the ACM}, 65(3):12:1--12:46, 2018.
\newblock \href{https://doi.org/10.1145/3148227}{doi:10.1145/3148227}.
  \href{https://arxiv.org/abs/1211.1506v1}{arXiv:1211.1506v1}.

\bibitem{DeligkasEtAl2024}
Argyrios Deligkas, George~B. Mertzios, Paul~G. Spirakis, and Viktor Zamaraev.
\newblock Approximate and randomized algorithms for computing a second
  {Hamiltonian} cycle.
\newblock {\em Algorithmica}, 86:2766--2785, 2024.
\newblock
  \href{https://doi.org/10.1007/s00453-024-01238-z}{doi:10.1007/s00453-024-01238-z}.

\bibitem{FilosGoldberg}
Aris Filos-Ratsikas and Paul~W. Goldberg.
\newblock The complexity of splitting necklaces and bisecting ham sandwiches.
\newblock In {\em 51st Annual ACM SIGACT Symposium on Theory of Computing
  ({STOC} 2019)}, pages 638--649, 2019.
\newblock
  \href{https://doi.org/10.1145/3313276.3316334}{doi:10.1145/3313276.3316334}.
  \href{https://arxiv.org/abs/1805.12559v2}{arXiv:1805.12559v2}.

\bibitem{GoosEtAl2020}
Mika G{\"o}{\"o}s, Pritish Kamath, Katerina Sotiraki, and Manolis Zampetakis.
\newblock On the complexity of modulo-$q$ arguments and the
  {Chevalley}--{Warning} theorem.
\newblock In {\em 35th Computational Complexity Conference ({CCC} 2020)},
  volume 169 of {\em LIPIcs}, pages 19:1--19:42, 2020.
\newblock
  \href{https://doi.org/10.4230/LIPIcs.CCC.2020.19}{doi:10.4230/LIPIcs.CCC.2020.19}.

\bibitem{Grigni2001}
Michelangelo Grigni.
\newblock A {Sperner} lemma complete for {PPA}.
\newblock {\em Information Processing Letters}, 77(5--6):255--259, 2001.
\newblock
  \href{https://doi.org/10.1016/S0020-0190(00)00152-6}{doi:10.1016/S0020-0190(00)00152-6}.

\bibitem{Hajiaghayi2026}
Mohammad Hajiaghayi.
\newblock Quadratic {Chevalley} over the binary field is {PPA}-complete.
\newblock Hexagon preprint 2612.03067v1, December 2026.
\newblock \href{https://hexagonmath.org/2612.03067v1}{Online}.

\bibitem{ChevalleyLean}
Mohammad Hajiaghayi.
\newblock {Quadratic Chevalley} over the binary field, {Lean} sources.
\newblock Revision 2274d68, definitions and statement of Lemma 4.1, 2026.
\newblock
  \href{https://github.com/hajiaghayi/Chevalley/tree/2274d68e74eb26163e12b303d91985d1b653106c}{Online}.

\bibitem{Hollender2019}
Alexandros Hollender.
\newblock The classes {PPA}-$k$: Existence from arguments modulo $k$.
\newblock In {\em Web and Internet Economics ({WINE} 2019)}, volume 11920 of
  {\em Lecture Notes in Computer Science}, pages 214--227. Springer, 2019.
\newblock
  \href{https://doi.org/10.1007/978-3-030-35389-6_16}{doi:10.1007/978-3-030-35389-6\_16}.
  \href{https://arxiv.org/abs/1912.03729v2}{arXiv:1912.03729v2}.

\bibitem{KlockerEtAl2020}
Benedikt Klocker, Herbert Fleischner, and Günther~R. Raidl.
\newblock A lower bound for the smallest uniquely {Hamiltonian} planar graph
  with minimum degree three.
\newblock {\em Applied Mathematics and Computation}, 380:125233, 2020.
\newblock
  \href{https://doi.org/10.1016/j.amc.2020.125233}{doi:10.1016/j.amc.2020.125233}.
  See the remark after Proposition~2.2 in
  \href{https://ac.tuwien.ac.at/files/tr/ac-tr-19-007.pdf}{Technical Report
  AC-TR-19-007} (2019), p.~3.

\bibitem{Krawczyk1999}
Adam Krawczyk.
\newblock The complexity of finding a second {Hamiltonian} cycle in cubic
  graphs.
\newblock {\em Journal of Computer and System Sciences}, 58(3):641--647, 1999.
\newblock
  \href{https://doi.org/10.1006/jcss.1998.1611}{doi:10.1006/jcss.1998.1611}.

\bibitem{Leder2012}
Fabian~Rico Leder.
\newblock Uniquely {Hamiltonian} graphs.
\newblock Diploma thesis, TU Wien, 2012.
\newblock
  \href{https://repositum.tuwien.at/handle/20.500.12708/160080}{Online}.
  Degree-preserving construction attributed in the remark following Proposition
  2.2 of AC-TR-19-007.

\bibitem{Lockhart}
Edward Lockhart.
\newblock The involution ({Lonely}) characterization and completeness theorem
  for {PPA}, 2026.
\newblock CSLib Frontier,
  \href{https://github.com/cslib-community/cslib-frontier/blob/7c25159ebb6c524deab1ccb0128ec99b9b4c1baf/CslibFrontier/Computability/Complexity/Classes/TFNP/Subclasses/Lonely.lean}{\texttt{Lonely.lean}},
  revision \texttt{7c25159}. See the converse reduction via dart pairing.

\bibitem{MikkelstrupThomassen2027}
Christian~M{\o}ller Mikkelstrup and Carsten Thomassen.
\newblock Exponentially many lollipop switches in cubic, bipartite, cyclically
  8-edge-connected graphs of arbitrarily large tree-width.
\newblock {\em Discrete Mathematics}, 350(4):115580, 2027.
\newblock
  \href{https://doi.org/10.1016/j.disc.2026.115580}{doi:10.1016/j.disc.2026.115580}.

\bibitem{Papadimitriou1994}
Christos~H. Papadimitriou.
\newblock On the complexity of the parity argument and other inefficient proofs
  of existence.
\newblock {\em Journal of Computer and System Sciences}, 48(3):498--532, 1994.
\newblock
  \href{https://doi.org/10.1016/S0022-0000(05)80063-7}{doi:10.1016/S0022-0000(05)80063-7}.
  \href{https://kam.mff.cuni.cz/~matousek/cla/papadimitriou-parityarguments-complexity.pdf}{Full
  text}.

\bibitem{Poljak1993}
Svatopluk Poljak.
\newblock On existence theorems.
\newblock {\em Discrete Mathematics}, 111(1--3):423--434, 1993.
\newblock
  \href{https://doi.org/10.1016/0012-365X(93)90180-2}{doi:10.1016/0012-365X(93)90180-2}.

\bibitem{Rubinstein2016b}
Aviad Rubinstein.
\newblock {Settling the complexity of computing approximate two-player Nash
  equilibria}.
\newblock In {\em 57th Annual IEEE Symposium on Foundations of Computer
  Science}, pages 258--265, 2016.
\newblock
  \href{https://doi.org/10.1109/FOCS.2016.35}{doi:10.1109/FOCS.2016.35}.
  \href{https://arxiv.org/abs/1606.04550}{arXiv:1606.04550}.

\bibitem{Rubinstein2016a}
Aviad Rubinstein.
\newblock {Inapproximability of Nash Equilibrium}.
\newblock {\em SIAM Journal on Computing}, 47(3):917--959, 2018.
\newblock \href{https://doi.org/10.1137/15M1039274}{doi:10.1137/15M1039274}.
  \href{https://arxiv.org/abs/1405.3322}{arXiv:1405.3322}.

\bibitem{Schlesinger2026}
Samuel Schlesinger.
\newblock Completeness of canonical total search problems.
\newblock CSLib Frontier, revision 7c25159, 2026.
\newblock
  \href{https://github.com/cslib-community/cslib-frontier/blob/7c25159ebb6c524deab1ccb0128ec99b9b4c1baf/CslibFrontier/Computability/Complexity/Classes/TFNP/Subclasses/Completeness.lean}{\texttt{Completeness.lean}}.
  \href{https://github.com/cslib-community/cslib-frontier/blob/7c25159ebb6c524deab1ccb0128ec99b9b4c1baf/CslibFrontier/Computability/Complexity/Classes/TFNP/Subclasses.lean}{\texttt{Subclasses.lean}}.
  \href{https://github.com/cslib-community/cslib-frontier/tree/7c25159ebb6c524deab1ccb0128ec99b9b4c1baf/CslibFrontier/Computability}{Library
  sources}.

\bibitem{Thomason1978}
A.~G. Thomason.
\newblock {Hamiltonian} cycles and uniquely edge colourable graphs.
\newblock In B{\'e}la Bollob{\'a}s, editor, {\em Advances in Graph Theory},
  volume~3 of {\em Annals of Discrete Mathematics}, pages 259--268.
  North-Holland, 1978.
\newblock
  \href{https://doi.org/10.1016/S0167-5060(08)70511-9}{doi:10.1016/S0167-5060(08)70511-9}.
  \href{https://web.archive.org/web/20260617133155id_/https://www.dpmms.cam.ac.uk/~agt2/HC.pdf}{Archived
  scan}.

\bibitem{Tseitin1968}
G.~S. Tseitin.
\newblock On the complexity of derivation in propositional calculus.
\newblock In Jörg Siekmann and Graham Wrightson, editors, {\em Automation of
  Reasoning}, pages 466--483. Springer, 1983.
\newblock
  \href{https://doi.org/10.1007/978-3-642-81955-1_28}{doi:10.1007/978-3-642-81955-1\_28}.
  Russian original, 1968.

\bibitem{Tutte1946}
W.~T. Tutte.
\newblock On {Hamiltonian} circuits.
\newblock {\em Journal of the London Mathematical Society}, s1-21(2):98--101,
  1946.
\newblock
  \href{https://doi.org/10.1112/jlms/s1-21.2.98}{doi:10.1112/jlms/s1-21.2.98}.
  For the attribution to {Smith}, see {Deligkas} et al. (2024), p.~2767.

\bibitem{Zhong2018}
Liang Zhong.
\newblock The complexity of {Thomason}'s algorithm for finding a second
  {Hamiltonian} cycle.
\newblock {\em Bulletin of the Australian Mathematical Society}, 98(1):18--26,
  2018.
\newblock
  \href{https://doi.org/10.1017/S0004972718000242}{doi:10.1017/S0004972718000242}.

\end{thebibliography}}
\end{document}